\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Bias monotonicity and curvature of the speed on high-density percolation clusters},
  pdfauthor={Yiheng Fang}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\cE}{\mathcal E}
\newcommand{\cC}{\mathcal C}
\newcommand{\cB}{\mathcal B}
\newcommand{\PP}{\mathbb P}
\newcommand{\Pp}{\mathbf P}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert_2}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\diam}{diam}
\newcommand{\sph}{\mathbb S^{d-1}}
\title{Bias monotonicity and curvature of the speed\\
on high-density percolation clusters}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Consider a biased random walk on the infinite cluster of Bernoulli bond
percolation on $\mathbb Z^d$, $d\ge2$. On every compact subinterval of
$(0,\infty)$, the Euclidean speed has strictly positive bias derivative
at sufficiently high density, uniformly over all directions of the bias.
We prove a first-order expansion of the velocity in the closed-edge
probability $q$. The remainder and its first two bias derivatives are
uniformly $O(q^2)$. The proof uses regeneration at strict records and
a comparison of the probabilities of length-$t$ histories at $q$ and
$q+\varepsilon/t$. In each dimension we construct a single direction
for which the logarithm and the reciprocal of the speed both change
curvature on each of $d-1$ disjoint intervals, all within one interval
of strict increase. Thus neither log-concavity nor convexity of the
reciprocal holds in general even on the increasing part of the curve.
\end{abstract}



\section{Introduction}

A stronger bias favors steps in the direction of the field. On a
percolation cluster it also makes it harder for the walk to leave a dead
end. The competition between these effects leads to a transition from
positive to zero speed as the bias increases
\cite[Theorem~1.2]{FH}. How does the speed vary before this transition?
Ben Arous and Fribergh \cite[Section~4.3.1, Questions~4.1 and~4.3]{BAF}
ask whether the speed is unimodal in the bias and what regularity it
has as a function of the model parameters.

We study the speed on a fixed compact interval of positive biases as the
density of open edges tends to one. We show that a single density
threshold suffices for strict increase throughout the interval, in
every direction. The main estimate is a differentiable expansion of
the velocity about the fully open lattice. Control of a second bias
derivative also lets us examine the shape of the speed curve. For a
direction $u$ with $u_1>u_2>\cdots>u_d>0$, the weight of
step $e_i$ relative to $e_1$ on the fully open lattice is
$\exp\{-\lambda(u_1-u_i)\}$. Choosing the gaps $u_1-u_i$ on widely
separated scales produces repeated changes of curvature of both the
logarithm and the reciprocal of the speed.

\subsection{Model and statements}

Let $\cE=\{\pm e_i:1\le i\le d\}$, where $e_1,\ldots,e_d$ are the
coordinate vectors in $\R^d$ and $d\ge2$. Under $\PP_p$ each unoriented
nearest-neighbor edge of $\Z^d$ is independently open with probability
$p=1-q$. Write $\omega_{xy}$ for its indicator, $\cC(x)$ for the open
component of $x$, and set
\[
 I=\{|\cC(0)|=\infty\},\qquad \theta(p)=\PP_p(I),\qquad
 p_c(d)=\inf\{p:\theta(p)>0\}.
\]
For $p_c(d)<p<1$ we condition on $I$, so that the walk starts on the
unique infinite open cluster. Fix a bias strength $\lambda>0$ and
a direction $u\in\sph=\{y\in\R^d:\norm{y}=1\}$. Put $h(x)=u\cdot x$.
The discrete-time walk starts at $X_0=0$. Its edge conductances and
transition probabilities at vertices of positive degree are
\[
 c_{xy}=\omega_{xy}\exp\{\lambda(h(x)+h(y))\},\qquad
 P^\omega(x,x+e)=
 \frac{\omega_{x,x+e}e^{\lambda h(e)}}
      {\sum_{f\in\cE}\omega_{x,x+f}e^{\lambda h(f)}} .
\]
For the unconditioned walk we make isolated vertices absorbing. We write
$\Pp_q$ for the joint law of the environment
and walk before conditioning, using the closed-edge parameter as subscript.
The velocity and speed are
\[
 V(\lambda,p,u)=\lim_{n\to\infty}\frac{X_n}{n},\qquad
 v(\lambda,p,u)=\norm{V(\lambda,p,u)} .
\]
We prove that the limit exists almost surely under $\Pp_q(\,\cdot\mid I)$
and is deterministic in the range we use. The Euclidean speed accounts
for any component of the velocity orthogonal to $u$.

The velocity on the fully open lattice will serve as the expansion point.
Write
\begin{equation}\label{eq:F}
\begin{aligned}
 Z&=\sum_{i=1}^d\cosh(\lambda u_i),&
 \rho_e&=\frac{e^{\lambda h(e)}}{2Z},\\
 F&=\sum_{e\in\cE}\rho_e e,&
 F_i&=\frac{\sinh(\lambda u_i)}{Z}.
\end{aligned}
\end{equation}
We suppress $\lambda,u$ in $U(q)=V(\lambda,1-q,u)$ and put $U(0)=F$.
Primes denote bias derivatives with $p,u$ held fixed. We take no
derivatives in $u$.

\begin{theorem}[Uniform expansion]\label{th:exp}
Let $0<a<b<\infty$. There are $p_0\in(p_c(d),1)$ and $C<\infty$
depending only on $d,a,b$ such that, for $p_0<p<1$ and every unit $u$,
$v,v'>0$ on $[a,b]$. For each unit $u$, the limit
\[
 G(\lambda,u)=\lim_{q\downarrow0}\frac{U(q)-F}{q}
\]
exists, and for $0<q<1-p_0$ and $j=0,1,2$,
\begin{equation}\label{eq:exp}
 \sup_{\norm{u}=1,\ \lambda\in[a,b]}
 \norm{\partial_\lambda^j\bigl(U(q)-F-qG\bigr)}
 \le Cq^2 .
\end{equation}
For fixed $u$, the functions $U(q)$ and $G$ are twice continuously
differentiable in $\lambda$ on a neighborhood of $[a,b]$.
\end{theorem}

\begin{theorem}[Changes of curvature]\label{th:curve}
In each dimension $d\ge2$ there exist a unit vector $u$, a compact interval
$K\subset(0,\infty)$ and $d-1$ pairwise disjoint closed intervals in the
interior of $K$, each with two fixed interior points $\lambda_-<\lambda_+$,
with the following property. For all $p<1$ sufficiently close to one,
$v,v'>0$ on $K$ and at every such pair
\begin{align*}
 (\log v)''(\lambda_-)&>0>(\log v)''(\lambda_+),\\
 (1/v)''(\lambda_-)&<0<(1/v)''(\lambda_+).
\end{align*}
\end{theorem}

On an interval of positive speed, the superlevel set $\{v\ge t\}$
for $t>0$ is both
$\{\log v\ge\log t\}$ and $\{1/v\le1/t\}$. Either concavity of
$\log v$ or convexity of $1/v$ would therefore make all such sets
intervals. Theorem~\ref{th:curve} rules out both sufficient conditions
for unimodality even on a compact interval where $v'>0$.

\subsection{Previous work}

For each fixed nonzero bias vector, Fribergh
\cite[Theorem~2.2]{Fribergh} proved $U(q)=F+qG+o(q)$.
In particular, the coefficient in Theorem~\ref{th:exp} is already
known. To state his formula, let $H_e(x,y)$ be the expected number
of visits to $y$ starting from $x$, including time zero, when the
only closed edge is $\{0,e\}$. Let $d_e=(F-\rho_e e)/(1-\rho_e)$
be the drift at the origin in that environment. In our notation
the formula reads
\[
 G=\sum_{e\in\cE}(F\cdot e)\bigl(H_e(0,0)-H_e(e,0)\bigr)(d_e-F).
\]
Fribergh \cite[Remark~2.3]{Fribergh} also compared the projections
of the velocity onto the bias direction at two fixed bias strengths
for densities sufficiently close to one. The density threshold in
that comparison can depend on the pair. To handle arbitrarily close
biases at a common density, we control the bias derivatives of the
error in the expansion. For the Euclidean speed we also need the
sign of the derivative of $\norm{F}$, which follows from a covariance
identity in Section~\ref{sec:bias}.

Sznitman \cite[Theorem~2.4 and Proposition~3.3]{Sznitman} developed the
regeneration structure for this walk and proved moment bounds at weak
bias. Fribergh and Hammond \cite[Theorems~1.2 and~4.3]{FH} identified
the critical bias and obtained regeneration tail bounds at fixed
parameters. In related models, Gantert, Meiners and M\"uller \cite{GMM}
studied regularity of the speed for percolation on a ladder, and Berger,
Gantert and Nagel \cite{BGN} established differentiability for
uniformly elliptic random conductances and monotonicity under a
small-disorder assumption. Here even a small positive $q$ allows
conductances to vanish.

\subsection{Outline of the proof}

Section~\ref{sec:reg} establishes the estimates needed to differentiate
a regeneration formula. We first bound the probability that a vertex
on a large cluster has no short open path to greater height. A Dirichlet
form estimate along these paths controls both slow progress and late
returns below a record. The latter estimate must also cover finite
clusters, since we test whether a record is a regeneration point
before conditioning the walk to lie on the infinite cluster.

Two features of the regeneration law are important for uniformity.
At a strict record we prescribe all edges of maximal height increment,
including ties. This fixes the law of the environment seen at the next
step in the half-space that the walk must stay in. We then express
block probabilities using finite histories. Comparing the weight of
a history of length $t$ at $q$ with its weight at $q+\varepsilon/t$
bounds the cost of each differentiation by a factor of order $t$,
even at $q=0$.

Section~\ref{sec:bias} proves Theorem~\ref{th:exp} from these estimates.
In Section~\ref{sec:curvature} we analyze the fully open lattice on
$d-1$ bias scales and use the expansion to transfer the curvature
signs to the percolation cluster.

\section{Uniform regeneration estimates}\label{sec:reg}

Fix $0<a<b<\infty$ and put $\alpha=a/2$ and $\beta=2b$.
We work on $[\alpha,\beta]$ to allow differentiation at both endpoints
of $[a,b]$.

\begin{proposition}\label{prop:reg}
There exist $q_*\in(0,1/2)$ and $C<\infty$ depending only on $d,a,b$
with the following properties. For $0\le q\le q_*$,
$\alpha\le\lambda\le\beta$ and $u\in\sph$, we have $\theta(1-q)>0$
and the walk conditioned on $I$ has a deterministic limiting velocity.
For fixed $u$, the mixed derivatives of $U$ up to order two in each
variable are continuous on $[0,q_*/2]\times[\alpha,\beta]$, with
one-sided derivatives at the boundary. Uniformly on this rectangle
and over all directions,
\begin{equation}\label{eq:mixed}
 \max_{0\le i,j\le2}\norm{\partial_q^i\partial_\lambda^j U(q)}
 \le C .
\end{equation}
\end{proposition}

Throughout this section $C_d$ depends only on $d$, and $C$ depends
only on $d,a,b$. These constants may change from line to line.
We decrease $q_*$ as needed, always in terms of $d,a,b$ alone.

\subsection{Closed cuts and paths to greater height}

Write $Q_n=[-n,n]^d\cap\Z^d$. All boxes below are coordinate boxes with
the induced nearest-neighbor graph. Two edges are adjacent for the
purpose of counting cuts if they belong to the same unit coordinate
square. The boundary of a box consists of the vertices on its faces.

\begin{lemma}\label{lem:cuts}
Let $A$ be an open component inside a box, and let $D$ be a component
of the vertex complement of $A$, using all lattice edges in the box.
The cut between $D$ and its complement in the box consists of closed
edges and is connected under square adjacency. In a box with $N$ edges,
the probability of a connected set of at least $\ell$ closed edges is at
most $N(C_d q)^\ell$, also if a prescribed collection of edges is forced
open.
\end{lemma}

\begin{proof}
Every component of the complement shares a lattice edge with $A$, so both
sides of the cut are connected in the lattice graph. A cut edge must
have its endpoint outside $D$ in $A$ and is therefore closed.
Each square meets the cut evenly, and all its cut edges belong to the
same adjacency class. Thus each class meets each square evenly.
The parity statement extends to every closed walk. Indeed, interchanging
successive steps on distinct axes changes the walk by a square, and the
new intermediate vertex remains in the box. Grouping steps by axis in
this way leaves one-dimensional closed walks, which traverse every edge
evenly. If two classes existed, one could cross on an edge in one class,
return on an edge in the other, and join the endpoints within the two
sides. This would meet the first class just once.

The adjacency degree is at most $6(d-1)$. A connected set of size at
least $\ell$ contains a connected subset of size $\ell$. A traversal of
a spanning tree of the subset takes $2(\ell-1)$ steps from its root.
Counting these traversals and multiplying by $q^\ell$ proves the bound.
Forcing edges open can only decrease this probability.
\end{proof}

We record two consequences for the conditioning. For small $q$,
\begin{equation}\label{eq:theta}
 1-\theta(1-q)\le C_d q^2 .
\end{equation}
Indeed, if the origin component has finite maximum $\ell^\infty$ radius
$r$, apply Lemma~\ref{lem:cuts} in $Q_{r+1}$ with $D$ containing the
connected boundary. Along a coordinate attaining radius $r$, the
component visits at least $r+1$ levels. From a vertex on each level go
in both directions along a different axis to the boundary. This gives
at least $2(r+1)$ distinct cut edges. The sum over $r\ge0$ is bounded
by $\sum_{r\ge0}C_d(r+2)^d(C_dq)^{2(r+1)}$.

For completeness, two fixed vertices in distinct infinite components
give two disjoint open components inside $Q_n$ for all large $n$.
Take $A$ to be the first box component and $D$ to contain the second.
The cut meets a fixed lattice path joining the vertices. It also meets
the boundary since both components reach the boundary and the boundary
is connected in the lattice graph. Its size is at least $n-O(1)$ by
square connectivity. By Lemma~\ref{lem:cuts} the probability of such
a cut tends to zero. A countable union over pairs proves uniqueness.
Existence almost surely follows by taking $k$ disjoint translates of
$Q_n$. If $\theta_n$ is the probability of a connection from center
to boundary inside one box, the probability of no infinite component is
at most $(1-\theta_n)^k+k(\theta_n-\theta(p))$. Let $n$ and then $k$
tend to infinity, using $\theta_n\downarrow\theta(p)>0$.

Choose $e_*\in\cE$ with $h(e_*)=m=\max_i|u_i|\ge1/\sqrt d$,
breaking ties deterministically. Use signed, permuted coordinates with
$e_*=e_1$ for the following construction. For $R\ge1$ integral, let
\[
 B_R(x)=x+\bigl(([-R,2dR]\times[-R,R]^{d-1})\cap\Z^d\bigr).
\]
Its top face has first coordinate
$x_1+2dR$. Every point there has height at least
$h(x)+(d+1)mR$. Call the box bad if the open component of $x$ inside
it meets the boundary but misses the top.

\begin{lemma}\label{lem:boxes}
The probability that $B_R(x)$ is bad is at most
$C_d R^d(C_dq)^R$, also with prescribed open edges. If no such box
is bad for $x\in Q_n$, every $x\in Q_n$ whose open component has
$\ell^\infty$ diameter greater than $4dR$ has a simple open path inside
$B_R(x)$ to a vertex $z$ with $h(z)-h(x)\ge R/\sqrt d$.
\end{lemma}

\begin{proof}
In a bad box let $A$ be the open component of $x$ in the box and
$D$ the component of its vertex complement containing the top face,
as in Lemma~\ref{lem:cuts}. If $A$ reaches a transverse face, its
projection perpendicular to the first axis contains at least $R+1$
points by connectivity. The corresponding lines parallel to the first axis each cross
the cut on their way to the top. Otherwise $A$ reaches the bottom,
so each layer from the bottom through $x$ meets $D^c$. If one such
layer lies entirely in $D^c$, all its vertical lines cross the cut.
In the remaining case each layer contains a transverse cut edge.
Lemma~\ref{lem:cuts} now gives the probability bound. The diameter
assumption forces the component of $x$ to reach the boundary from
inside the box, hence also the top if the box is good.
\end{proof}

\subsection{A height estimate and the first downcrossing}

At a regeneration point reached by a step $e_*$, the predecessor
has relative position $-e_*$. Several edges from this predecessor
may reach the new record height. To allow for ties, put
\[
 \cB=\bigl\{\{-e_*,-e_*+e\}:e\in\cE,\ h(e)=m\bigr\}.
\]
Write $\Pp_q^*$ for the joint law with these edges forced open and all
others independent as before. In particular $0$ is connected to $-e_*$.
Let
\[
 \tau=\inf\{n\ge1:h(X_n)<0\},\qquad E=\{\tau=\infty\},
 \qquad s=\Pp_q^*(E).
\]
Under $\Pp_q^*$, $E$ implies $I$ up to a null set, since on a finite
component the walk reaches $-e_*$ almost surely. We will need a
bound on the first downcrossing time that includes walks on such
finite components.

\begin{lemma}\label{lem:height}
For $q_*$ sufficiently small, uniformly for $0\le q\le q_*$,
$\alpha\le\lambda\le\beta$ and all unit $u$, we have for $n\ge1$
\begin{align}
 \Pp_q(I,\ h(X_n)\le\sqrt n)+
 \Pp_q^*(I,\ h(X_n)\le\sqrt n)&\le C n^{-100},
 \label{eq:low}\\
 \Pp_q^*(\tau=n)&\le C n^{-100}.
 \label{eq:return}
\end{align}
Moreover, $s\ge s_*>0$ for a constant depending only on $d,a,b$.
\end{lemma}

\begin{proof}
We choose the box size logarithmic in $n$. This keeps the cost of
comparing conductances within a box below a small power of $n$.
Decreasing $q_*$ then makes the probability of a bad box small enough
to sum over all possible starting points of the comparison paths.
Take
\[
 R=\left\lceil\frac{\log(n+1)}{100(1+\beta)d^2}\right\rceil .
\]
Under either law the probability that some $B_R(x)$ with $x\in Q_n$
is bad is at most $C_d(2n+1)^d R^d(C_dq)^R$ by
Lemma~\ref{lem:boxes}. Choosing $q_*$ so small that
\[
 \log(1/(C_dq_*))\ge100(1+\beta)d^2(101+2d)
\]
bounds this probability by $C_dn^{-100}$, since $R\le C_d n$.
We work outside this exceptional event.

We use two restrictions of $P^\omega$, killing on exit from the indicated
set. The first is to $D=Q_n\cap\cC(0)$ when $I$ occurs. The second,
under the prescribed law, is to $D=Q_n\cap\cC(0)\cap\{h\ge0\}$, with
no size assumption on $\cC(0)$. Write $P_D$ for either kernel and
$\pi(x)=\sum_{y\sim x}c_{xy}$ on $\cC(0)$. In both cases the component
contains an edge, so $\pi$ is positive on it. Extend a real function
$f$ on $D$ by zero outside $D$.
Its Dirichlet form is
\[
 \mathcal D(f)=\langle f,(1-P_D)f\rangle_\pi
 =\sum_{\{y,z\}\subset\cC(0),\ y\sim z}c_{yz}(f(y)-f(z))^2 ,
\]
where each edge is counted once.

If $\diam_\infty\cC(0)>4dR$, use Lemma~\ref{lem:boxes} to choose a
path $\gamma_x$ for every $x\in D$, ending at $z_x$ of height at least
$h(x)+R/\sqrt d$. Otherwise only the second restriction occurs and we
choose simple paths to $z_x=-e_*$, where $f(z_x)=0$. These paths may leave
$D$ since the form counts edges across the killing boundary. In both cases the
paths have length at most $C_dR^d$ and remain within $\ell^\infty$
distance $4dR$ of their starting points. Thus at most $C_dR^d$ paths
can use any given edge or end at any given vertex.

For an edge $\{y,z\}$ on $\gamma_x$, the bounds
$e^{2\lambda h(x)-\lambda}\le\pi(x)\le 2d e^{2\lambda h(x)+\lambda}$
give
\[
 \frac{\pi(x)}{c_{yz}}\le 2d e^{\beta+8\beta d^2R}.
\]
For endpoints of the height-increasing paths, using the same $\lambda$
at both vertices, we also have for $R\ge2\sqrt d$
\[
 \frac{\pi(x)}{\pi(z_x)}
 \le 2d e^{-2\lambda(R/\sqrt d-1)}
 \le 2d e^{-\alpha R/\sqrt d}.
\]
Cauchy--Schwarz along $\gamma_x$ gives
\[
 f(x)^2\le 2|\gamma_x|\sum_{\{y,z\}\in\gamma_x}(f(y)-f(z))^2
             +2f(z_x)^2,
\]
where $|\gamma_x|$ counts edges. Multiply by $\pi(x)$ and sum over
$x\in D$. In the first term the length bound and the multiplicity
of an edge each cost a factor $C_dR^d$. In the second term we pay
only for the multiplicity of an endpoint, and the term vanishes
for small components. The two ratio bounds therefore give
\begin{equation}\label{eq:energy}
 \|f\|_{2,\pi}^2\le
 C_d R^{2d} e^{\beta+8\beta d^2R}\mathcal D(f)
 +C_dR^d e^{-\alpha R/\sqrt d}\|f\|_{2,\pi}^2 .
\end{equation}
Since $R\to\infty$ with $n$, the last coefficient is at most $1/2$
for all sufficiently large $n$, uniformly in the parameters. Moreover,
\[
 R^{2d} e^{\beta+8\beta d^2R}
 \le C\bigl(1+\log(n+1)\bigr)^{2d}(n+1)^{2/25}=o(n^{1/4}).
\]
Absorbing the endpoint term in \eqref{eq:energy} now gives
$\|f\|_{2,\pi}^2\le n^{1/4}\mathcal D(f)$ for all sufficiently large $n$.

The kernel is self-adjoint and has nonnegative entries. Applying the
upper quadratic form bound to $|f|$ also bounds the absolute value of
$\langle f,P_D f\rangle_\pi$. Hence
$\|P_D\|_{2,\pi}\le1-n^{-1/4}$. For $H_0\ge0$, Cauchy--Schwarz gives
\begin{align*}
 P_D^\ell\one_{\{h\le H_0\}}(0)
 &\le \left(\frac{\pi(D\cap\{h\le H_0\})}{\pi(0)}\right)^{1/2}
        e^{-\ell n^{-1/4}}\\
 &\le C_d n^{d/2}\exp\{\beta(1+H_0)-\ell n^{-1/4}\}.
\end{align*}
A path of length at most $n$ stays in $Q_n$. For \eqref{eq:low} use
the first restriction with $(\ell,H_0)=(n,\sqrt n)$. For
\eqref{eq:return} use the second with $(n-1,1)$, since the height just
before downcrossing is at most one. In both cases
the negative term in the exponent is of order $n^{3/4}$, whereas
the positive term is at most $\beta(1+\sqrt n)$. Adding the exceptional
probability proves \eqref{eq:low} and \eqref{eq:return}, after enlarging
$C$ to cover bounded $n$.

On the fully open lattice $\exp(-2\lambda h(X_n))$ is a martingale by
\eqref{eq:F}. From height $y>0$ the probability of ever reaching
height at most zero is at most $e^{-2\lambda y}$ by stopping at a
bounded time and passing to the limit. The probability of stepping
first along $e_*$ is at least $1/(2d)$, so at $q=0$ we have
$s\ge s_0=(1-e^{-2\alpha/\sqrt d})/(2d)$.
Choose $N$ so large that $\sum_{n>N} C n^{-100}\le s_0/4$ with the
constant from \eqref{eq:return}. With $N$ fixed, decrease $q_*$
so that the probability of a closed edge incident to $Q_N$ is at most
$2d(2N+1)^dq_*\le s_0/4$. Coupling the first $N$ steps with the fully
open walk and using \eqref{eq:return} for the remaining times gives
$s\ge s_0/2$.
\end{proof}

\subsection{Trials at strict records}

We reveal the states of all edges incident to the current vertex just
before each step, retaining earlier observations. A strict record is a
time $r\ge1$ with $h(X_r)>\max_{j<r}h(X_j)$. Under either initial law,
start a trial at the first strict record. Given a trial at $r$ with
$X_r=x$, require every edge from $x$ of height increment $m$ to be
open and the next step to be $e_*$. If either requirement fails, the
failure is declared at $r+1$. Otherwise call $r+1$ a candidate and
wait for the first time the walk goes strictly below $h(X_{r+1})$.
If this happens, declare failure at that time. After a declared failure
start the next trial at the first strict record strictly later than the
declaration. Records are always taken over the entire history. A candidate
with no subsequent downcrossing is successful. Let $T$ be the time of
the successful candidate, with $T=\infty$ if none exists.

As in the regeneration construction of \cite[Section~2]{Sznitman},
we prescribe the maximal edges at a record. The following observation
explains why the history up to a candidate is sufficient. Before the
departure from $x$, all earlier departure sites have height strictly
below $h(x)$. Both endpoints of every edge already examined therefore
have height strictly below $h(x)+m$. The initial prescribed edges, if
present, have height at most zero at both endpoints. In particular all
maximal edges at $x$ are fresh. Of the edges examined on departure from
$x$, precisely the maximal ones touch the half-space
$\{h\ge h(x)+m\}$. Translated by $-X_{r+1}$ these edges form $\cB$,
and all of them are open at a candidate.

Consequently, conditional on any finite candidate history of positive
probability, the translated path and its observations at departures
through the step of first downcrossing have law $\Pp_q^*$
stopped at $\tau$, including the possibility $\tau=\infty$. This follows
first for each finite horizon by independence of the unexamined edges
and the fresh step choices, then for the whole stopped path. In particular
the conditional probability of success is $s$, and given success the
translated path and observations have law $\Pp_q^*(\,\cdot\mid E)$
independently of the history. We use this argument only at candidates
identified from finite histories. The successful time $T$ itself need
not be a stopping time.

\begin{lemma}\label{lem:tail}
For either initial law $\mathcal P=\Pp_q$ or $\Pp_q^*$,
\begin{equation}\label{eq:tail}
 \mathcal P(I,\ T>n)\le C n^{-18},\qquad n\ge1 .
\end{equation}
\end{lemma}

\begin{proof}
At a trial start, condition on the history before revealing the new
edges at the record. The probability of success is at least
$\eta=2^{-d}s_* /(2d)$ for $q\le1/2$. Indeed, there are at most $d$
maximal edges, and if all are open the chance of taking $e_*$ is at
least $1/(2d)$. Lemma~\ref{lem:height} supplies the remaining factor
$s_*$. The probability that the first $k$ trials all start
and fail is at most $(1-\eta)^k$ by iteration over finite failure
histories. By \eqref{eq:return}, given a trial start, the probability of
a failure declared more than $k$ steps later is at most
$C k^{-99}$ for $k\ge2$.

Put $k=\lfloor n^{1/5}\rfloor$. Exclude the event that the first $k$
trials start and fail, and the event that one of the first $k$ trials
starts and takes more than $k$ steps to fail. If $T>n$, every trial begun before time $n$
must eventually fail. There are fewer than $k$ such trials and each
increases the running maximum by at most $k+1$, including the record
step. This also covers a trial still in progress at time $n$, since
we have bounded its entire duration on the event of failure.
In the waiting periods no new record occurs until the next trial.
Allowing one further record at $n$, the maximum up to $n$ is at most
$k(k+1)+1<\sqrt n$ for large $n$. Thus \eqref{eq:low} gives the bound
\[
 C n^{-100}+(1-\eta)^k+C k^{-98}
\]
on the probability in \eqref{eq:tail}. This implies the claim, adjusting
the constant for small $n$.
\end{proof}

\subsection{Block probabilities and differentiation}

A candidate history of length $t$ records the path through the candidate
step, with all observations at departures up to time $t-1$. It includes
finite declarations of failure for every previous trial. It imposes no
condition after time $t$. Write $\Gamma_t^0$ for these histories under
the ordinary initial condition, and $\Gamma_t^*$ for histories under
the prescribed initial condition with $h(X_j)\ge0$ for $0\le j\le t$.
We record only the states of the edges examined, allowing all such
assignments compatible with the trial rules and the path, even those
with zero weight at $q=0$. For fixed $u$ each family is finite and
independent of $q$ and $\lambda$. With $\sigma=0,*$, let
\begin{equation}\label{eq:weight}
 w_q^\sigma(\gamma)=q^{k(\gamma)}(1-q)^{l(\gamma)}
 \prod_{j=0}^{t-1} P^\omega(X_j,X_{j+1}).
\end{equation}
Here $k,l$ count distinct closed and open edges revealed, excluding
prescribed edges, so $k+l\le2dt$. The product uses only these observations
and the prescribed states. A history leading to a candidate cannot
have visited an isolated site before that step.

Let $\nu_0$ be the law of the history through $T$ under
$\Pp_q(\,\cdot\mid I)$ and $\nu_*$ its law under
$\Pp_q^*(\,\cdot\mid E)$. Lemma~\ref{lem:tail} shows that both laws
are supported on finite histories. We claim that
\begin{equation}\label{eq:block}
 \nu_0(\gamma)=\frac{s}{\theta(1-q)}w_q^0(\gamma),\qquad
 \nu_*(\gamma)=w_q^*(\gamma).
\end{equation}
To see this, write $\Pp_q^0=\Pp_q$. Let $H_\gamma$ be the event of
observing the prefix $\gamma\in\Gamma_t^\sigma$, and let $L_t$ denote
an event $L$ of the translated path and its observations from time $t$
onward. The stopped law at the candidate gives
\[
 \Pp_q^\sigma(H_\gamma,\ T=t,\ L_t)
 = w_q^\sigma(\gamma)\,\Pp_q^*(E\cap L).
\]
Indeed, all prior failures are recorded in $H_\gamma$, so that on this
event $T=t$ means precisely that the translated path stays nonnegative.
Success implies $I$ almost surely, since a finite component would force
a return to the preceding record vertex. For $\sigma=*$ the prefix
itself is nonnegative, so success also implies $E$. Dividing the identity
by $\theta(1-q)$ or $s$, respectively, gives \eqref{eq:block} on taking
$L$ to be the whole space. In particular, for $\sigma=*$ the factor
$s$ for success at the candidate cancels the probability $s$ of the
initial conditioning event. For general $L$ the identity gives the
independent future law $\Pp_q^*(\,\cdot\mid E)$ in both cases.

The translated future starts at a strict record, so the first new
strict record relative to that starting point is also a record of the
whole path. Iterating the construction with each successful candidate
as the new time zero gives
a first block of law $\nu_0$ followed by independent path blocks of common law
$\nu_*$, independent also of the first. For $\gamma$ of length $t$ let
$x(\gamma)=X_t-X_0$. With sums over $t\ge1$ we have
\begin{equation}\label{eq:ratio}
 (A,B)=\sum_t\sum_{\gamma\in\Gamma_t^*}
 (x(\gamma),t)w_q^*(\gamma),\qquad U(q)=A/B,\qquad B\ge1 .
\end{equation}
Indeed, \eqref{eq:tail} gives finite means. The strong law applied to
lengths and displacements gives the ratio at block endpoints. The length
of the next block divided by the number of blocks tends to zero by
differencing the partial sums of lengths after normalization. Since the
steps have length at most one, the same limit holds at all times.

Only the probabilities of the subsequent blocks enter \eqref{eq:ratio}.
We can therefore differentiate the velocity without differentiating
either conditioning probability in \eqref{eq:block}.

\begin{lemma}\label{lem:weights}
For $\sigma\in\{0,*\}$, $0\le q\le q_*/2$,
$\alpha\le\lambda\le\beta$ and $0\le i,j\le2$,
\begin{equation}\label{eq:derweights}
 \sum_{\gamma\in\Gamma_t^\sigma}
 \bigl|\partial_q^i\partial_\lambda^j w_q^\sigma(\gamma)\bigr|
 \le C t^{i+j-18},\qquad t\ge1 .
\end{equation}
\end{lemma}

\begin{proof}
Set $\varepsilon=q_*/4$ and $q'=q+\varepsilon/t\le q_*$. For
$0\le r\le2$ the binomial theorem gives
\[
 |\partial_q^r q^k|\le r!(t/\varepsilon)^r(q')^k .
\]
Indeed, for $k\ge r$ the term with $r$ powers of $\varepsilon/t$
in $(q+\varepsilon/t)^k$ gives the inequality. For $k<r$ the derivative
vanishes. This also covers $q=0$, where histories with one or two
closed edges can contribute to the derivatives.
Since $l\le2dt$ and $q_*\le1/2$,
\[
 (1-q)^l\le (1-q')^l \exp(2l\varepsilon/t),\qquad
 |\partial_q^r(1-q)^l|\le (4dt)^r(1-q)^l.
\]
Only the step product in \eqref{eq:weight} depends on $\lambda$.
The derivative of the logarithm of each factor is the chosen height
increment minus its local mean. The second derivative is minus the
local variance. Thus the first two log derivatives of the product are
bounded in absolute value by $2t$ and $t$, respectively.
By the product rule,
\[
 |\partial_q^i\partial_\lambda^j w_q^\sigma(\gamma)|
 \le C\varepsilon^{-i} t^{i+j} w_{q'}^\sigma(\gamma).
\]
For $t\ge2$, write $\mathcal P_{q'}^\sigma$ for the corresponding
initial law ($\Pp_{q'}$ or $\Pp_{q'}^*$). By \eqref{eq:block},
\[
 s(q')\sum_{\gamma\in\Gamma_t^\sigma} w_{q'}^\sigma(\gamma)
 \le \mathcal P_{q'}^\sigma(I,\ T>t-1)
 \le C t^{-18}.
\]
Here $s(q')$ denotes the no-downcrossing probability at $q'$. It is
bounded below by $s_*$, and $\varepsilon$ depends only on $d,a,b$.
Together these estimates give \eqref{eq:derweights}. At $t=1$
the families are empty.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:reg}]
The conditioning is well defined by \eqref{eq:theta}, and
\eqref{eq:ratio} gives existence of the velocity. For a fixed $u$,
each finite sum at length $t$ in \eqref{eq:ratio} is polynomial
in $q$ and smooth in $\lambda$. Since $\norm{x(\gamma)}\le t$,
Lemma~\ref{lem:weights} bounds the sum of the norms of the differentiated
terms by $C t^{1+i+j-18}\le C t^{-13}$. The series for $A,B$
and all the indicated derivatives converge absolutely and uniformly.
Integrating the derivative series successively in each variable justifies
termwise differentiation, including the one-sided limits at $q=0$.
In $BU=A$ we can now solve for each derivative of $U$ by induction
on total order. Since $B\ge1$ and only finitely many products of factors
bounded by $C$ occur, this gives \eqref{eq:mixed}.
\end{proof}

\section{Expansion and monotonicity in the bias}\label{sec:bias}

For a step on the fully open lattice, differentiation of the mean
height increment gives the variance of that increment. For the
Euclidean norm $w=\norm{F}$ the corresponding quantity is a covariance.
Its sign follows from the ordering of the signed coordinate steps.

\begin{lemma}\label{lem:cov}
For $\lambda>0$ and $u\in\sph$ we have $w>0$ and
\begin{equation}\label{eq:cov}
 ww'=\frac12\sum_{e,f\in\cE}\rho_e\rho_f
 \bigl(F\cdot(e-f)\bigr)\bigl(h(e)-h(f)\bigr)>0.
\end{equation}
Every summand is nonnegative.
\end{lemma}

\begin{proof}
The formula for $F$ gives $w>0$.
Differentiating $\rho_e$ gives $\rho_e'=\rho_e(h(e)-u\cdot F)$.
Thus $F\cdot F'$ is the covariance of $F\cdot Y$ and $h(Y)$ for
a step $Y$ with law $\rho$. Symmetrizing yields \eqref{eq:cov}.
Since $F\cdot e=\sinh(\lambda h(e))/Z$ for each signed step $e$,
the two differences have the same sign. The pair $e_*,-e_*$
contributes strictly positively.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:exp}]
At $q=0$ the increments are independent with law $\rho$ in
\eqref{eq:F}, so $U(0)=F$. By Proposition~\ref{prop:reg},
$G=\partial_q U(0)$ exists. In particular \eqref{eq:ratio} gives
the absolutely convergent representation
\[
 G=\frac{1}{B(0)}
 \sum_{t\ge1}\sum_{\gamma\in\Gamma_t^*}
 \bigl(x(\gamma)-tF\bigr)
 \left.\partial_q w_q^*(\gamma)\right|_{q=0}.
\]
Only histories with at most one observed closed edge contribute here.
By uniqueness of the first-order coefficient, this series equals the
Green function expression of \cite[Theorem~2.2]{Fribergh}.
Taylor's formula at $q=0$ gives, for $0\le j\le2$,
\[
 \partial_\lambda^j\bigl(U(q)-F-qG\bigr)
 =\int_0^q(q-r)\,\partial_r^2\partial_\lambda^j U(r)\,\dd r .
\]
This proves \eqref{eq:exp} for $q\le q_*/2$. The mixed bounds also give
uniform $C^2$ convergence in the bias, since the first two bias
derivatives of $G$ and $G$ itself are uniformly bounded.

By Lemma~\ref{lem:cov} and continuity on the product of $[a,b]$ and
the unit sphere, $w$ and $w'$ have strictly positive minima.
Uniform convergence first gives $v\ge\frac12\min w$ for small $q$. On this range
\[
 v'=\frac{U(q)\cdot\partial_\lambda U(q)}{\norm{U(q)}}
 \longrightarrow w'
\]
uniformly, so $v'>0$ after reducing $q$ further.
Since $p_c(d)\le1-q_*$ by \eqref{eq:theta}, we may choose $p_0$
with $0<1-p_0<q_*/2$ so that all conclusions hold for $p_0<p<1$.
The larger interval $[\alpha,\beta]$ in Proposition~\ref{prop:reg}
provides the asserted derivatives at $a$ and $b$.
\end{proof}

\section{Changes of curvature at separated scales}\label{sec:curvature}

The full-lattice formula \eqref{eq:F} has a useful limit when several
coordinates of $u$ are close to its largest coordinate. At bias
$\lambda$, a gap of order $1/\lambda$ produces a nontrivial relative
weight. Choosing the gaps on different scales makes it possible to
vary one such weight at a time.

\begin{proof}[Proof of Theorem~\ref{th:curve}]
For $0<\delta<1$ define
\[
\begin{aligned}
 g_1&=0,& g_i&=\delta^{d+1-i}\quad(2\le i\le d),\\
 L_\delta&=\left(\sum_i(1-g_i)^2\right)^{1/2},&
 u_i&=\frac{1-g_i}{L_\delta}.
\end{aligned}
\]
Fix $2\le k\le d$ and put $\lambda=L_\delta s/g_k$ for $s>0$.
Multiplication by $2e^{-s/g_k}$ transforms $\cosh(\lambda u_i)$
and $\sinh(\lambda u_i)$, respectively, into
\[
 e^{-s g_i/g_k}+e^{-s(2-g_i)/g_k}
 \quad\text{and}\quad
 e^{-s g_i/g_k}-e^{-s(2-g_i)/g_k}.
\]
On every compact subinterval of $(0,\infty)$ the second exponential
tends to zero in $C^2$ as $\delta\downarrow0$. The first tends in
$C^2$ to $1$, $e^{-s}$ or $0$ according as $i<k$, $i=k$ or $i>k$.
Indeed, when a rate $r$ diverges, $r^j e^{-rs}$ tends to zero
uniformly there for $j=0,1,2$. Hence for $m=k-1$,
\begin{equation}\label{eq:profile}
 w(L_\delta s/g_k,u)\longrightarrow
 W_m(s):=\frac{\sqrt{m+e^{-2s}}}{m+e^{-s}}
 \qquad\text{in }C^2_{\mathrm{loc}}((0,\infty)).
\end{equation}
The limiting numerator and denominator are bounded away from zero.

Put $z=e^{-s}$, $\ell=\log W_m$ and $D=mz/(m+z)^2>0$. With primes
now denoting derivatives in $s$, we have
\[
 \ell'(s)=\frac{z}{m+z}-\frac{z^2}{m+z^2}
          =\frac{mz(1-z)}{(m+z)(m+z^2)}.
\]
Using $\dd/\dd s=-z\,\dd/\dd z$ gives
\[
 \frac{\ell''}{D}
 =2z\left(\frac{m+z}{m+z^2}\right)^2-1,\qquad
 \frac{(\ell')^2}{D}=\frac{mz(1-z)^2}{(m+z^2)^2}.
\]
At $z=3/4$ the first quantity is at least $1/2$, and the second is
at most $3/64$ since $m\ge1$. At $z=1/4$ the first is at most
$25/32-1<0$. As
$(1/W_m)''=((\ell')^2-\ell'')/W_m$, these are the two required pairs
of signs at $s_-=\log(4/3)$ and $s_+=\log 4$.

For each $k$ use the interval and points
\[
 I_k=\frac{L_\delta}{g_k}[s_-/2,2s_+],\qquad
 \lambda_{k,\pm}=\frac{L_\delta}{g_k}s_\pm .
\]
For $2\le k<d$, the scale $L_\delta/g_k$ is $1/\delta$ times the
scale $L_\delta/g_{k+1}$. Thus $\delta<s_-/(4s_+)$ ensures that
the intervals are disjoint. Passing from $s$ to $\lambda$ multiplies
the second derivatives by the positive factor $(g_k/L_\delta)^2$.
By \eqref{eq:profile} we may fix a single $\delta$ below this threshold
so small that every strict sign holds for $w$ at the indicated points.
Fix this $u$ and a compact interval $K\subset(0,\infty)$ containing
all $I_k$ in its interior.

By Theorem~\ref{th:exp}, $U(q)$ converges to $F$ in $C^2(K)$.
Since $w$ has a positive minimum on $K$,
the functions $v,\log v,1/v$ converge in $C^2(K)$ to $w,\log w,1/w$,
respectively, as $p\uparrow1$. All finitely many strict signs persist
for every sufficiently high density, and $v,v'>0$ throughout $K$.
\end{proof}

\section{Discussion}

The curvature changes in Theorem~\ref{th:curve} occur while the speed
is strictly increasing. They come from the relative probabilities of
different forward steps and are already present on the fully open
lattice. For the percolation walk, the order of the choices matters.
We first fix the direction and all the bias scales, and only then
choose the density close enough to one.

Theorem~\ref{th:exp} excludes local maxima on any prescribed compact
subinterval of $(0,\infty)$ once the density is sufficiently high.
The threshold depends on the interval. The result leaves open the
behavior as the bias tends to zero or diverges with the density
tending to one. In particular, it does not settle global unimodality
or determine the location or height of a maximum.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}